\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\erf}{\mathrm{erf}}
\newcommand{\erfc}{\mathrm{erfc}}
\newcommand{\Ai}{\mathrm{Ai}}
\newcommand{\Bi}{\mathrm{Bi}}
\newcommand{\Ein}{\mathrm{Ein}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\cj}[1]{\overline{#1}}

\begin{document}

\title[Transcendence of resonances]{Transcendence of resonances:\\ Landau damping, Aharonov--Bohm scattering
and the Stark $\delta$-atom}
\author{Shawn Krisman}

\begin{abstract}
A zero of a classical special function is usually a zero of a combination of E-functions whose coefficients involve
a transcendental constant such as $\sqrt\pi$, $\Gamma(1/3)$ or $\Gamma(\nu)$. If the constant is real but the function
is not real on the real axis, then a single zero $s$ gives two equations, the zero condition at $s$ and its complex
conjugate at $\bar s$, and the constant can be eliminated between them. The Siegel--Shidlovskii theorem then forbids
the eliminated relation as soon as the values of the underlying E-functions at $s$ and $\bar s$ are as independent as
possible. We use this to prove: for real algebraic $k\lambda_D$, every root of Landau's dispersion relation
$1+k^2\lambda_D^2+\zeta Z(\zeta)=0$ for a Maxwellian plasma is transcendental, and likewise for several Maxwellian
species; for rational $\nu$ with $2\nu\notin\ZZ$, every zero of $H^{(1)}_\nu$ and $K_\nu$ on the principal branch
$-\pi<\ph z\le\pi$, every zero of $H^{(2)}_\nu$ with $-\pi<\ph z<\pi$, and every zero of $Y_\nu$ off the positive real
axis, is transcendental, so every resonance (on the principal sheet) of a hard disk of algebraic radius pierced by an
Aharonov--Bohm flux $\alpha\in\QQ$ with $2\alpha\notin\ZZ$ is transcendental; and every resonance of the
one-dimensional Stark $\delta$-atom $-d^2/dx^2-\lambda\delta(x)+Fx$ with real algebraic $\lambda\ne0$ and algebraic
$F>0$ is transcendental. We also show that a nonzero combination $\alpha\Ai+\beta\Bi$ ($\alpha,\beta$ algebraic) has at
most one algebraic zero, and that it has none unless $\alpha=-\sqrt3\beta$ (then the zero is $0$) or the argument of a
certain ratio is a multiple of $\pi/3$. Three controls show where the method stops: a Lorentzian plasma, half-integer
orders, and the creeping-wave combination $\Ai+i\Bi$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The complex frequencies of damped waves and the resonances of open quantum systems are zeros of special functions:
the Landau roots of a Maxwellian plasma are zeros of the continued plasma dispersion function, scattering resonances
of a disk are zeros of Hankel functions, and Stark resonances are zeros of combinations of Airy functions. These
functions are combinations of E-functions, but the coefficients involve transcendental constants ($\sqrt\pi$,
$\Gamma(\nu)$, $\Gamma(1/3)$). Siegel's theorem \cite{Sie29} on the zeros of $J_\nu$ works because there the constant is a
common factor. In \cite{CE} we showed that when a constant survives, two special points eliminate it, and the
Siegel--Shidlovskii theorem then gives statements of the form ``at most one zero is algebraic''.

This paper rests on one observation. Suppose the constant $\kappa$ is real, the E-functions have real Taylor
coefficients, but the function $\Psi$ itself is not real (because of an explicit factor $i$, or a complex algebraic
coefficient). Then a zero $s$ of $\Psi$ gives, after complex conjugation, a second equation at $\bar s$ involving the
\emph{same} $\kappa$. One zero is then enough to eliminate $\kappa$, and the outcome is ``every zero is
transcendental'', not ``at most one''. The elimination is elementary (Lemma~\ref{lem:re}); the content lies in the
independence of the E-function values at $s$ and $\bar s$, which we take from \cite{CE} or prove
(Proposition~\ref{prop:h2}, a mild extension of classical several-point results; see Remark~\ref{rem:h2lit}),
and in the bookkeeping of the points with $\bar s/s$ special, where the method genuinely fails.

\subsection*{Results} $\Qbar$ is the field of algebraic numbers in $\CC$, and $\ph$ is the principal argument.
\begin{itemize}
\item \emph{Landau damping} (Theorems~\ref{thm:L} and~\ref{thm:L2}). If $k\lambda_D$ is real and $k^2\lambda_D^2$ is
algebraic, every root $\zeta$ of $1+k^2\lambda_D^2+\zeta Z(\zeta)=0$ is transcendental, hence so is every Landau
frequency $\omega/\omega_p=\sqrt2\,k\lambda_D\zeta$ when $k\lambda_D\ne0$ is algebraic. The same holds for any number of
Maxwellian species with algebraic ratios $\lambda_1^2/\lambda_s^2$ of squared Debye lengths (that is, of
$n_sZ_s^2/T_s$: density, charge state and temperature) and algebraic ratios of thermal speeds (ion-acoustic waves).
\item \emph{Hankel functions} (Theorem~\ref{thm:H} and Corollary~\ref{cor:hankel}). For $\nu\in\QQ$ with $2\nu\notin\ZZ$,
every zero of $H^{(1)}_\nu$ and $K_\nu$ on the principal branch $-\pi<\ph z\le\pi$ is transcendental, and so is every
zero of $H^{(2)}_\nu$ with $-\pi<\ph z<\pi$ and every zero of $Y_\nu$ off the positive real axis. (On the ray
$\ph z=\pi$, $H^{(2)}_\nu$ has no zeros unless $3\nu\in\ZZ$, and at most one algebraic zero.) Consequently every
resonance of the Aharonov--Bohm hard disk with flux $\alpha\in\QQ$, $2\alpha\notin\ZZ$, and algebraic radius is
transcendental (Corollary~\ref{cor:ab}).
\item \emph{Airy combinations} (Theorem~\ref{thm:AC}, a short extension of \cite[Thm.~1.2]{CE}). For algebraic $p,q\ne0$,
the function $pc_1f+qc_2g$ has at most one algebraic zero; with $\theta=\arg(p/q)$, it lies on $\RR$, $\omega^2\RR$ or
$\omega\RR$ according as $\theta\equiv0$, $\frac\pi3$ or $-\frac\pi3\pmod\pi$, and there is no algebraic zero at all if
$\theta\notin\frac\pi3\ZZ$. Every $\alpha\Ai+\beta\Bi$ with $\alpha\ne\pm\sqrt3\beta$ is of this form; the two
remaining cases are multiples of $f$ (no algebraic zero) and of $g$ (the single algebraic zero $0$).
\item \emph{Stark $\delta$-atom} (Theorem~\ref{thm:S}). For real algebraic $\lambda\ne0$ and algebraic $F>0$, every
resonance of $-d^2/dx^2-\lambda\delta(x)+Fx$ on $L^2(\RR)$ is transcendental. The resonance condition itself is known
from the physics literature \cite{CGS03,Gel78,EK88}.
\end{itemize}
For real functions (such as $\Bi$ and $\erfc$) the conjugate of a zero is again a zero, so the ``at most one''
theorems of \cite{CE} already give that every non-real zero is transcendental (Remark~\ref{rem:star}). For $Y_\nu$ no
such theorem for complex zeros is in \cite{CE}; the statement above is Corollary~\ref{cor:hankel}(c). The new content
concerns functions that are not real; this is where the physics lies, since outgoing boundary conditions are not
invariant under conjugation.

The method stops exactly where it should. For a Lorentzian plasma the roots are algebraic; for half-integer
$\nu$ the zeros of $H^{(1)}_\nu$ can be algebraic; and for $\Ai+i\Bi$, whose zeros $\omega a_k$ are rotated Airy zeros,
the eliminated relation is an identity on the whole ray (Remarks~\ref{rem:lorentz}, \ref{rem:half}, \ref{rem:creep}).
We have not found the transcendence statements of Theorems~\ref{thm:L}, \ref{thm:L2}, \ref{thm:H} and~\ref{thm:S} and
Corollaries~\ref{cor:hankel} and~\ref{cor:ab} in the literature. Theorem~\ref{thm:AC} is a short consequence of
\cite[Prop.~3.1]{CE} extending \cite[Thm.~1.2]{CE} (its new part is the case ``no algebraic zero unless
$\theta\in\frac\pi3\ZZ$''), Remark~\ref{rem:star} is immediate from \cite{CE}, and Proposition~\ref{prop:h2} has
classical antecedents (Remark~\ref{rem:h2lit}). For zeros of E-functions themselves see Fischler and
Rivoal \cite{FR25}.

\subsection*{Organisation} Section~\ref{sec:inputs} lists what we use from \cite{CE}. Section~\ref{sec:re} is the
elimination lemma. Sections~\ref{sec:landau}--\ref{sec:airy} treat the plasma dispersion function, Bessel functions and
Airy functions, with the physical identifications. Section~\ref{sec:num} gives numerical examples and
Section~\ref{sec:open} open problems.

\section{Inputs from \cite{CE}}\label{sec:inputs}

We use the following results of \cite{CE}, with its numbering.
\begin{enumerate}[label=(I\arabic*)]
\item \emph{Theorem SS} \cite[\S2.1]{CE} (Shidlovskii's third fundamental theorem \cite[Ch.~4, \S4]{Shi89},
\cite[Thm.~1.1]{Beu06}): if E-functions $f_1,\dots,f_N$ with Taylor coefficients in one number field satisfy $Y'=AY$,
$A\in M_N(\Qbar(z))$, and $\xi\in\Qbar^\times$ is not a pole of $A$, then
$\trdeg_{\Qbar}\Qbar(f_i(\xi))=\trdeg_{\CC(z)}\CC(z)(f_i)$. Inhomogeneous systems are covered by adjoining $1$.
\item \emph{Generic points} \cite[Lemma~2.1]{CE}: if $V\subset\mathbb A^N$ is defined and irreducible over $\Qbar$, and
$x\in V(\CC)$ has $\trdeg_{\Qbar}\Qbar(x)=\dim V$, then every $P\in\Qbar[X]$ with $P(x)=0$ vanishes on $V$. Products of
such varieties are again irreducible over $\Qbar$.
\item \emph{Galois facts} \cite[\S2.2, (G2)--(G4)]{CE}: for $a\ne0$ and $\nu-\frac12\notin\ZZ$ the Bessel equation
$z^2y''+zy'+(a^2z^2-\nu^2)y=0$ has differential Galois group $\SL$ over $\CC(z)$, with exponential parts $\pm iaz$ at
$\infty$. (As usual, the transcendence degree of a Picard--Vessiot extension equals the dimension of its Galois
group.)
\item \emph{Product lemma} \cite[Lemma~2.2]{CE}: if rank-$2$ differential modules $M_1,\dots,M_m$ over $\CC(z)$ have
Galois group $\SL$ and pairwise different multisets of exponential parts at $\infty$, then $M_1\oplus\dots\oplus M_m$
has Galois group $\SL^m$.
\item \emph{Airy} \cite[\S3.1 and Prop.~3.1]{CE}: with $f(z)={}_0F_1(;\frac23;\frac{z^3}9)$,
$g(z)=z\,{}_0F_1(;\frac43;\frac{z^3}9)$ (entire, rational Taylor coefficients, $fg'-f'g=1$),
\begin{equation}\label{eq:aibi}
\Ai=c_1f-c_2g,\quad\Bi=\sqrt3(c_1f+c_2g),\quad c_1=\frac{3^{-2/3}}{\Gamma(2/3)},\ c_2=\frac{3^{-1/3}}{\Gamma(1/3)},\quad
c_1c_2=\frac{\sqrt3}{6\pi},
\end{equation}
and for $\omega^3=1$: $f(\omega z)=f(z)$, $g(\omega z)=\omega g(z)$. Let $M_u$ be the matrix with rows $(f,g)(u)$ and
$(f',g')(u)$. Then for $u,v\in\Qbar^\times$: (i) $M_u$ is a generic point of $\SL$ over $\Qbar$; (ii) if $u^3\ne v^3$,
$(M_u,M_v)$ is a generic point of $\SL\times\SL$; in particular $f(u),g(u),f(v),g(v)$ are algebraically independent.
\item \emph{Error function} \cite[\S5, Prop.~5.1]{CE}: $\erf(z)=\frac2{\sqrt\pi}zE(z^2)$ with
$E(w)={}_1F_1(\frac12;\frac32;-w)$, an E-function with rational coefficients; for pairwise distinct
$w_1,\dots,w_m\in\Qbar^\times$, the numbers $E(w_1),\dots,E(w_m)$ are algebraically independent over
$\Qbar(e^{-w_1},\dots,e^{-w_m})$. (The analogue for $\Ein$ is \cite[Prop.~6.1]{CE}.)
\item \emph{``At most one''} \cite[Thm.~1.2, Thm.~1.5, Cor.~1.6(b)]{CE}: the zeros of $\Ai,\Ai',\Bi,\Bi'$ together
contain at most one algebraic number; $\erfc$ has at most one algebraic zero.
\end{enumerate}
We also use the Lindemann--Weierstrass theorem in Baker's form \cite[Ch.~1, Thm.~1.4]{Bak75}: if $a_1,\dots,a_n\in\Qbar$ are
distinct and $b_1,\dots,b_n\in\Qbar^\times$, then $\sum b_je^{a_j}\ne0$. Special-function identities are quoted from
\cite{DLMF} by equation number.

\section{Reflection elimination}\label{sec:re}

For $P\in\CC[X_1,\dots,X_N]$ let $P^c$ be the polynomial with complex conjugate coefficients. If
$f=(f_1,\dots,f_N)$ are entire functions with real Taylor coefficients at $0$, then $\cj{f(s)}=f(\bar s)$, so
$\cj{P(f(s))}=P^c(f(\bar s))$ for all $s\in\CC$.

\begin{lemma}[Reflection elimination]\label{lem:re}
Let $f=(f_1,\dots,f_N)$ be entire with real Taylor coefficients, let $P_0,P_1\in\Qbar[X]$, and put
\[
R(X,Y)=P_0(X)P_1^c(Y)-P_1(X)P_0^c(Y)\in\Qbar[X,Y].
\]
Let $s\in\CC$.
\begin{enumerate}[label=(\alph*)]
\item If $\kappa_0P_0(f(s))+\kappa_1P_1(f(s))=0$ for some $(\kappa_0,\kappa_1)\in\RR^2\setminus\{0\}$, then
$R(f(s),f(\bar s))=0$. More generally, let $Q(\kappa;X)=\sum_{j=0}^d\kappa^jP_j(X)$ with $P_j\in\Qbar[X]$, and let
$\Res_d$ be the resultant of two polynomials of formal degree $d$ in $\kappa$. If $Q(\kappa;f(s))=0$ for some
$\kappa\in\RR$, then $\Res_d\bigl(Q(\cdot;f(s)),Q^c(\cdot;f(\bar s))\bigr)=0$.
\item Let $V,V'\subset\mathbb A^N$ be defined and irreducible over $\Qbar$, and suppose $(f(s),f(\bar s))$ is a generic
point of $V\times V'$ over $\Qbar$. If $P_0,P_1$ are linearly independent over $\CC$ as functions on $V$, and
$P_0^c,P_1^c$ do not both vanish identically on $V'$, then $\kappa_0P_0(f(s))+\kappa_1P_1(f(s))\ne0$ for every
$(\kappa_0,\kappa_1)\in\RR^2\setminus\{0\}$.
\item \emph{(Obstruction.)} The relation in \textup{(a)} excludes a zero at $s$ if and only if $R$ does not lie in
the ideal $I_s\subset\Qbar[X,Y]$ of polynomial relations of $(f(s),f(\bar s))$. If $f(\lambda z)=Mf(z)$ for some
$M\in\mathrm{GL}_N(\Qbar)$ and $\lambda=\bar s/s$, then $R(f(ts),f(t\bar s))=R(X,MX)|_{X=f(ts)}$ for all $t>0$; in
particular, if $R(X,MX)=0$ identically, the relation in \textup{(a)} holds at every point of the ray $\RR_{>0}s$, zero or
not, and gives no information there.
\item \emph{(Real points.)} If $s\in\RR$ and $P_0,P_1$ have real coefficients, then $R(f(s),f(\bar s))=R(f(s),f(s))=0$
identically. At real points the conjugate equation is the original one, and only two different zeros can eliminate
$\kappa$; this is why real zeros of real functions give ``at most one'' statements \cite{CE}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\kappa_0,\kappa_1$ are real, conjugation gives $\kappa_0P_0^c(f(\bar s))+\kappa_1P_1^c(f(\bar s))=0$. Thus
$(\kappa_0,\kappa_1)\ne0$ is in the kernel of the $2\times2$ matrix with rows $(P_0(f(s)),P_1(f(s)))$ and
$(P_0^c(f(\bar s)),P_1^c(f(\bar s)))$, whose determinant is $R(f(s),f(\bar s))$. In the general form, $\kappa$ is a common
root of $Q(\cdot;f(s))$ and of its conjugate $Q^c(\cdot;f(\bar s))$, so the Sylvester matrix of formal degrees $(d,d)$
annihilates $(\kappa^{2d-1},\dots,\kappa,1)^T$ and its determinant vanishes, whether or not the leading coefficients
vanish.

(b) If $R$ vanished on $V\times V'$, pick $y\in V'(\CC)$ with $(P_0^c(y),P_1^c(y))\ne(0,0)$; then
$P_1^c(y)P_0-P_0^c(y)P_1$ vanishes on $V$, a nontrivial linear relation. Hence $R$ does not vanish on $V\times V'$, so
$R(f(s),f(\bar s))\ne0$ by (I2), and (a) gives the claim.

(c) The first sentence is the definition of $I_s$. If $f(\lambda z)=Mf(z)$, then $f(t\bar s)=f(\lambda ts)=Mf(ts)$.

(d) $R(X,X)=P_0P_1-P_1P_0=0$ when $P_j^c=P_j$.
\end{proof}

\begin{remark}[Doubling]\label{rem:doubling}
By Theorem SS applied to the vector $(f(sz),f(\bar sz))$ (in the variable $z^{3/2}$ for Airy functions, as in
\cite[Prop.~3.1]{CE}), genericity in (b) amounts to the equality
$\trdeg_{\CC(z)}\CC(z)(f(sz),f(\bar sz))=\dim V+\dim V'$: the scalings $s$ and $\bar s$ of the differential system
must be independent. This holds for the Airy system when $s^3\notin\RR$ ((I5)(ii) with $v=\bar s$), for the Bessel
system of order $\nu\in\QQ$, $2\nu\notin\ZZ$, when $s^2\notin\RR$ (Proposition~\ref{prop:h2}), and, relative to the
exponentials, for $E$ and $\Ein$ at any two distinct points ((I6)); for $\erf$ at $z$ this means $z^2\notin\RR$. The
typical failure is a symmetry as in (c); for Airy functions $f(\omega z)=f(z)$, $g(\omega z)=\omega g(z)$, and
$\bar s=\omega s$ exactly on the line $\omega\RR$.
\end{remark}

\section{Landau damping}\label{sec:landau}

\subsection{The dispersion relation}
The plasma dispersion function \cite{FC61} is $Z(\zeta)=\pi^{-1/2}\int_\RR e^{-x^2}(x-\zeta)^{-1}dx$ for $\Im\zeta>0$; it
extends to an entire function, $Z(\zeta)=i\sqrt\pi\,w(\zeta)$ with $w(\zeta)=e^{-\zeta^2}\erfc(-i\zeta)$
\cite[7.2.3]{DLMF}. For electrostatic waves in a Maxwellian electron plasma with immobile ions, with velocity
distribution $F_0(v)=(2\pi)^{-1/2}v_t^{-1}e^{-v^2/2v_t^2}$, the dielectric function for $\Im\omega>0$ is
\[
\varepsilon(k,\omega)=1-\frac{\omega_p^2}{k^2}\int_\RR\frac{F_0'(v)}{v-\omega/k}\,dv=1+\frac{1+\zeta Z(\zeta)}{k^2\lambda_D^2},
\qquad\zeta=\frac{\omega}{\sqrt2\,kv_t},\quad\lambda_D=\frac{v_t}{\omega_p}
\]
(substitute $v=\sqrt2v_tx$ and use $F_0'=-vF_0/v_t^2$). Landau's prescription \cite{Lan46} is to continue
$\varepsilon(k,\cdot)$ from $\Im\omega>0$ (we take $k>0$, so that $\Im\omega>0$ means $\Im\zeta>0$; the
function $D_k$ below depends on $k$ only through $k^2$); the damped modes (Landau roots) are the zeros of the continuation
\cite{FC61,KT73}. Writing $k$ for $k\lambda_D$, they are the roots of
\begin{equation}\label{eq:landau}
D_k(\zeta):=1+k^2+\zeta Z(\zeta)=0,\qquad \frac\omega{\omega_p}=\sqrt2\,k\zeta .
\end{equation}
Since $\erfc(-i\zeta)=1+\erf(i\zeta)$ and $\erf(i\zeta)=\frac2{\sqrt\pi}i\zeta E(-\zeta^2)$,
\begin{equation}\label{eq:Zrep}
Z(\zeta)=i\sqrt\pi\,e^{-\zeta^2}-2\zeta e^{-\zeta^2}E(-\zeta^2).
\end{equation}
Thus $D_k(\zeta)=A+i\sqrt\pi B$ with
\[
A=1+k^2-2\zeta^2e^{-\zeta^2}E(-\zeta^2),\qquad B=\zeta e^{-\zeta^2}.
\]

\begin{theorem}\label{thm:L}
Let $k\in\CC$ with $k^2\in\Qbar$.
\begin{enumerate}[label=(\roman*)]
\item Every root $\zeta$ of \eqref{eq:landau} with $\zeta^2\notin\RR$ is transcendental.
\item If $k$ is real, \eqref{eq:landau} has no root with $\zeta^2\in\RR$. Hence every root is transcendental, and if
moreover $k\ne0$ is algebraic, every Landau frequency $\omega/\omega_p=\sqrt2k\zeta$ is transcendental.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $\zeta\in\Qbar$ be a root with $\zeta^2\notin\RR$. The constant $\sqrt\pi$ is real and $E$ has real coefficients,
so conjugating $A+i\sqrt\pi B=0$ gives $\bar A-i\sqrt\pi\bar B=0$, where $\bar A=1+\bar k^2-2\bar\zeta^2e^{-\bar\zeta^2}E(-\bar\zeta^2)$
and $\bar B=\bar\zeta e^{-\bar\zeta^2}$. Eliminating $\sqrt\pi$ (Lemma~\ref{lem:re}(a)) gives
\begin{equation}\label{eq:landau-elim}
A\bar B+\bar AB=0.
\end{equation}
Put $w_1=-\zeta^2$, $w_2=-\bar\zeta^2$. These are algebraic, nonzero, and distinct because $\zeta^2\notin\RR$.
Equation \eqref{eq:landau-elim} is a linear relation $\gamma_0+\gamma_1E(w_1)+\gamma_2E(w_2)=0$ with coefficients in
$\Qbar(e^{-w_1},e^{-w_2})$ (only $\zeta,\bar\zeta,k^2,\bar k^2\in\Qbar$ and $e^{\pm w_j}$ occur), and
\[
\gamma_1=-2\zeta^2\bar\zeta\,e^{-\zeta^2-\bar\zeta^2}\ne0,
\]
since $E(w_1)$ occurs only in $A$. This contradicts (I6). The case $w_2=-w_1$ (that is, $\zeta^2\in i\RR$) is
included: (I6) only requires the points to be distinct.

(ii) Let $k$ be real. If $\zeta=x\in\RR$, then by \eqref{eq:Zrep} $\Im D_k(x)=\sqrt\pi xe^{-x^2}$, which vanishes only
at $x=0$, where $D_k(0)=1+k^2\ne0$. If $\zeta=iy$ with $y\in\RR\setminus\{0\}$, then $Z(iy)=i\sqrt\pi e^{y^2}\erfc(y)$, and
\eqref{eq:landau} becomes
\[
1+k^2=\sqrt\pi\,y\,e^{y^2}\erfc(y).
\]
For $y<0$ the right side is negative. For $y>0$,
$\erfc(y)=\frac2{\sqrt\pi}\int_y^\infty e^{-t^2}dt<\frac2{\sqrt\pi}\int_y^\infty\frac ty e^{-t^2}dt=\frac{e^{-y^2}}{\sqrt\pi\,y}$,
so the right side is $<1\le1+k^2$. Hence every root has $\zeta^2\notin\RR$, and (i) applies.
\end{proof}

The restriction to real $k$ in (ii) is needed: for $-1<k^2<0$ the equation $1+k^2=\sqrt\pi ye^{y^2}\erfc(y)$ has a
solution $y>0$, giving a root on $i\RR$, about which (i) says nothing.

\subsection{Several species}
With several Maxwellian species $s=1,\dots,n$ (thermal speeds $v_s$, Debye lengths $\lambda_s$),
$\varepsilon=1+\sum_s(k\lambda_s)^{-2}(1+\zeta_sZ(\zeta_s))$ with $\zeta_s=\omega/(\sqrt2kv_s)$
\cite{FC61,KT73}. With $\zeta=\zeta_1$, $\mu_s=v_1/v_s$, $\alpha_s=\lambda_1^2/\lambda_s^2=n_sZ_s^2T_1/(n_1Z_1^2T_s)$ (densities
$n_s$, charge states $Z_s$, temperatures $T_s$) and $k$ for $k\lambda_1$, the
roots of $\varepsilon$ are the roots of
\begin{equation}\label{eq:landau2}
k^2+\sum_{s=1}^n\alpha_s\bigl(1+\mu_s\zeta Z(\mu_s\zeta)\bigr)=0.
\end{equation}
Species with equal thermal speeds can be merged, so we may assume the $\mu_s$ distinct. For electrons and one ion
species this is the ion-acoustic dispersion relation.

\begin{theorem}\label{thm:L2}
Let $\alpha_1,\dots,\alpha_n>0$ be real algebraic, $\mu_1,\dots,\mu_n>0$ distinct algebraic, and $k$ real with
$k^2\in\Qbar$. Then every root $\zeta$ of \eqref{eq:landau2} is transcendental.
\end{theorem}

\begin{proof}
\emph{Axes.} For $\zeta=x\in\RR$, the imaginary part of the left side is $\sqrt\pi\sum_s\alpha_s\mu_sxe^{-\mu_s^2x^2}$,
which vanishes only at $x=0$, where the left side is $k^2+\sum\alpha_s>0$. For $\zeta=iy$, $y\in\RR\setminus\{0\}$, the
left side is $k^2+\sum_s\alpha_s(1-\phi(\mu_sy))$ with $\phi(t)=\sqrt\pi te^{t^2}\erfc(t)<1$ for all real $t$ (proof of
Theorem~\ref{thm:L}(ii)), so it is positive. Hence $\zeta^2\notin\RR$.

\emph{Elimination.} By \eqref{eq:Zrep} the equation is $A+i\sqrt\pi B=0$ with
\[
A=k^2+\sum_s\alpha_s-2\sum_s\alpha_s\mu_s^2\zeta^2e^{-\mu_s^2\zeta^2}E(-\mu_s^2\zeta^2),\qquad
B=\zeta\sum_s\alpha_s\mu_se^{-\mu_s^2\zeta^2}.
\]
Suppose $\zeta\in\Qbar$. As before, $A\bar B+\bar AB=0$. The $2n$ points $w_s=-\mu_s^2\zeta^2$ and
$\bar w_s=-\mu_s^2\bar\zeta^2$ are nonzero algebraic numbers, and they are pairwise distinct: $w_s=w_t$ or
$\bar w_s=\bar w_t$ forces $\mu_s=\mu_t$, and $w_s=\bar w_t$ gives $\zeta^2/\bar\zeta^2=\mu_t^2/\mu_s^2$, a positive
number of modulus $1$, so $\zeta^2=\bar\zeta^2\in\RR$. The coefficient of $E(w_1)$ in $A\bar B+\bar AB$ comes only from
$A\bar B$ and equals
\[
-2\alpha_1\mu_1^2\zeta^2e^{-\mu_1^2\zeta^2}\cdot\bar\zeta\sum_s\alpha_s\mu_se^{-\mu_s^2\bar\zeta^2}.
\]
The sum is nonzero by the Lindemann--Weierstrass theorem (distinct algebraic exponents $-\mu_s^2\bar\zeta^2$, nonzero
algebraic coefficients $\alpha_s\mu_s$). So we have a nontrivial linear relation among $1$ and the $E$-values at $2n$
distinct points, with coefficients in $\Qbar(e^{-w_s},e^{-\bar w_s})$, contradicting (I6).
\end{proof}

\begin{remark}[Control: Lorentzian plasma]\label{rem:lorentz}
For the Cauchy weight the analogue of $Z$ is $Z_L(\zeta)=\pi^{-1}\int_\RR(1+x^2)^{-1}(x-\zeta)^{-1}dx=-1/(\zeta+i)$
($\Im\zeta>0$, residue at $x=-i$). Inserted into \eqref{eq:landau}, it gives the algebraic root $\zeta=-i(1+k^2)/k^2$.
The argument fails at the axis step: on $\zeta=iy$ the equation reads $1+k^2=y/(y+1)$, which has a root $y<-1$, while
for the Maxwellian the right side $\sqrt\pi ye^{y^2}\erfc(y)$ is $<1$. Off the axes there is nothing to eliminate:
$Z_L$ contains no transcendental constant. The physical Lorentzian dielectric function behaves the same way:
for $F_0(v)=\frac{v_0}\pi(v^2+v_0^2)^{-1}$, integrating by parts and closing the contour in the lower half-plane gives
$\varepsilon=1-\omega_p^2/(\omega+ikv_0)^2$, with the algebraic roots $\omega=\pm\omega_p-ikv_0$ (for algebraic
$\omega_p,k,v_0$); there no E-function and no constant occur, and the method has no content.
\end{remark}

\section{Hankel functions and the Aharonov--Bohm disk}\label{sec:bessel}

Let $\nu\in\QQ$ with $2\nu\notin\ZZ$; in particular $\nu\notin\ZZ$ and $\nu-\frac12\notin\ZZ$. Put
$j_{\pm\nu}(x)={}_0F_1(;1\pm\nu;-x^2/4)$, E-functions with rational coefficients (Siegel \cite{Sie29}) satisfying
$xy''+(1\pm2\nu)y'+xy=0$. With principal powers ($-\pi<\ph z\le\pi$),
\begin{equation}\label{eq:Jj}
J_{\pm\nu}(z)=\frac{(z/2)^{\pm\nu}}{\Gamma(1\pm\nu)}\,j_{\pm\nu}(z)\qquad\text{\cite[10.2.2]{DLMF}}.
\end{equation}
From $\mathcal W\{J_\nu,J_{-\nu}\}=-2\sin(\nu\pi)/(\pi x)$ \cite[10.5.1]{DLMF} and
$\Gamma(1+\nu)\Gamma(1-\nu)=\nu\pi/\sin\nu\pi$, a short computation gives, in the coordinates
$(X_1,X_2,Y_1,Y_2)=(j_\nu,j_\nu',j_{-\nu},j_{-\nu}')(x)$,
\begin{equation}\label{eq:quadric}
W_x:\quad X_1Y_2-X_2Y_1-\frac{2\nu}xX_1Y_1=-\frac{2\nu}x .
\end{equation}
For $x\in\Qbar^\times$, $W_x$ is defined over $\Qbar$; its quadratic part is a nondegenerate form in four variables
(Hessian determinant $1$) and the constant is nonzero, so $W_x$ is a smooth affine quadric, irreducible of dimension
$3$. The projection $W_x\to(X_1,Y_1)$ is dominant (solve for $Y_2$ when $X_1\ne0$), so $X_1,Y_1$ are algebraically
independent functions on $W_x$.

\begin{proposition}\label{prop:h2}
Let $\nu\in\QQ$, $2\nu\notin\ZZ$, and $s,t\in\Qbar^\times$ with $s^2\ne t^2$. Then the eight numbers
$(j_{\pm\nu},j'_{\pm\nu})(s)$, $(j_{\pm\nu},j'_{\pm\nu})(t)$ form a generic point of $W_s\times W_t$ over $\Qbar$. In
particular $j_\nu(s),j_{-\nu}(s),j_\nu(t),j_{-\nu}(t)$ are algebraically independent.
\end{proposition}

\begin{proof}
The eight functions $j_{\pm\nu}(az)$, $\frac d{dz}j_{\pm\nu}(az)=aj'_{\pm\nu}(az)$, $a\in\{s,t\}$, are E-functions with
coefficients in $\QQ(s,t)$, satisfying a block-diagonal linear system over $\Qbar(z)$ singular only at $z=0$. Their
values at $z=1$ differ from the eight numbers in the statement by the factors $s,t$ on the derivatives.

For $a\in\{s,t\}$, $J_{\pm\nu}(az)$ is a fundamental system of $z^2y''+zy'+(a^2z^2-\nu^2)y=0$, whose Galois group is
$\SL$ with exponential parts $\pm iaz$ (I3). The multisets $\{\pm isz\}$ and $\{\pm itz\}$ differ because $t\ne\pm s$, so
by (I4) the Picard--Vessiot field of the direct sum has Galois group $\SL\times\SL$ and transcendence degree $6$ over
$\CC(z)$. By \eqref{eq:Jj}, $J_{\pm\nu}(az)$ and $j_{\pm\nu}(az)$ differ by the factors $(az/2)^{\pm\nu}/\Gamma(1\pm\nu)$,
which are algebraic over $\CC(z)$ since $\nu\in\QQ$; so the field generated by the $j$-functions and their derivatives
has the same transcendence degree $6$. (All functions are taken in the field of meromorphic functions on a small disc
around $z=1$, as in \cite[\S2.2]{CE}.) By Theorem SS the eight values have transcendence degree $6$. They lie on
$W_s\times W_t$, which is irreducible of dimension $6$, so the point is generic by (I2). The last claim follows from
the dominance of $(X_1,Y_1)$ on each factor.
\end{proof}

\begin{remark}[Antecedents]\label{rem:h2lit}
Proposition~\ref{prop:h2} is a mild extension of classical results, proved here for completeness. The algebraic
independence of the values of Siegel's normalised Bessel functions $K_\lambda$ and their derivatives at several
algebraic points with pairwise distinct squares is classical (Siegel \cite{Sie29} for one point, Shidlovskii for
several); see
\cite[Ch.~9, in particular \S7]{Shi89}, to which Binyamini, Kiro, Kozma and Pila \cite{BKKP} also refer for generic
rational non-integral orders. The version used here involves both $j_\nu$ and $j_{-\nu}$ (transcendence degree $3$ at each
point), which is not literally the $K_\lambda$ statement; the two-point independence for this system is also asserted in
\cite[\S7]{CE}. The functional input of the proof (transcendence degree $6$ over $\CC(z)$) is in addition a special
case of \cite[Thm.~3.1]{BKKP}, applied on $\mathbb P^1$ with $x=sz$, $y=tz$ and equal orders: that theorem gives
transcendence degree $6$ unless $y=\pm x$. (\cite{BKKP} is an arXiv preprint, not yet refereed; we do not rely on it.)
\end{remark}

\begin{theorem}\label{thm:H}
Let $\nu\in\QQ$ with $2\nu\notin\ZZ$.
\begin{enumerate}[label=(\roman*)]
\item If $s\in\Qbar$, $s^2\notin\RR$, and $\alpha,\beta\in\Qbar^\times$, then $\alpha g_1j_\nu(s)+\beta g_2j_{-\nu}(s)\ne0$
for every $(g_1,g_2)\in\RR^2\setminus\{0\}$.
\item Let $a,b\in\Qbar^\times$. Every zero $s$ of $aJ_\nu+bJ_{-\nu}$ (principal branches) with $s^2\notin\RR$ is
transcendental.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Apply Lemma~\ref{lem:re}(b) with $f=(j_\nu,j_\nu',j_{-\nu},j_{-\nu}')$, $P_0=\alpha X_1$, $P_1=\beta Y_1$, $V=W_s$,
$V'=W_{\bar s}$. Since $\bar s^2=\cj{s^2}\ne s^2$, Proposition~\ref{prop:h2} with $t=\bar s$ gives genericity. $P_0,P_1$
are linearly independent on $W_s$, and $P_0^c=\bar\alpha X_1$ does not vanish on $W_{\bar s}$. Explicitly, the
eliminated relation is $\alpha\bar\beta\,j_\nu(s)j_{-\nu}(\bar s)-\bar\alpha\beta\,j_\nu(\bar s)j_{-\nu}(s)=0$.

(ii) Let $s\in\Qbar$ be such a zero. Multiplying $aJ_\nu(s)+bJ_{-\nu}(s)=0$ by $(s/2)^\nu\Gamma(1+\nu)\Gamma(1-\nu)$ and
using $(s/2)^\nu(s/2)^{-\nu}=1$ gives
\[
a\sigma\,\Gamma(1-\nu)\,j_\nu(s)+b\,\Gamma(1+\nu)\,j_{-\nu}(s)=0,\qquad\sigma=(s/2)^{2\nu}\in\Qbar^\times .
\]
Here $(\Gamma(1-\nu),\Gamma(1+\nu))$ is a real nonzero vector (finite as $\nu\notin\ZZ$), contradicting (i) with
$\alpha=a\sigma$, $\beta=b$.
\end{proof}

Only $\sigma\in\Qbar^\times$ is used, not its relation to $\bar\sigma$; so the choice of branch is immaterial. The
hypothesis $\nu\in\QQ$ is used three times: for $j_{\pm\nu}$ to be E-functions, for $\sigma\in\Qbar$, and (below) for
$\cos\nu\pi,\sin\nu\pi\in\Qbar$.

\begin{lemma}[Axes]\label{lem:axes}
Let $\nu\in\RR$ with $2\nu\notin\ZZ$ and $t>0$.
\begin{enumerate}[label=(\roman*)]
\item $H^{(1)}_\nu$ has no zeros on $\RR_{>0}\cup i\RR_{>0}\cup(-i\RR_{>0})$.
\item $Y_\nu$ has no zeros on $i\RR_{>0}\cup(-i\RR_{>0})$.
\item On the ray $\ph z=\pi$ (principal branches), $H^{(1)}_\nu$, $Y_\nu$ and $K_\nu$ have no zeros, and $H^{(2)}_\nu$ has
zeros only if $3\nu\in\ZZ$; a point $te^{\pi i}$ is a zero of $H^{(2)}_\nu$ if and only if
$J_{-\nu}(t)=e^{3\nu\pi i}J_\nu(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use $K_\nu(t)=\int_0^\infty e^{-t\cosh u}\cosh(\nu u)\,du>0$ \cite[10.32.9]{DLMF}, the rotation formulas
\cite[10.27.8]{DLMF}
\begin{align*}
K_\nu(z)&=\tfrac{\pi i}2e^{\nu\pi i/2}H^{(1)}_\nu(ze^{\pi i/2}) &&(-\pi\le\ph z\le\tfrac\pi2),\\
K_\nu(z)&=-\tfrac{\pi i}2e^{-\nu\pi i/2}H^{(2)}_\nu(ze^{-\pi i/2}) &&(-\tfrac\pi2\le\ph z\le\pi),
\end{align*}
the continuation formula $K_\nu(te^{\pi i})=e^{-\nu\pi i}K_\nu(t)-\pi iI_\nu(t)$ \cite[10.34.2]{DLMF}, and
$\cj{H^{(1)}_\nu(z)}=H^{(2)}_\nu(\bar z)$, $\cj{Y_\nu(z)}=Y_\nu(\bar z)$ \cite[10.11.9]{DLMF}. These give
\begin{align*}
H^{(1)}_\nu(it)&=-\tfrac{2i}\pi e^{-\nu\pi i/2}K_\nu(t),\qquad
H^{(2)}_\nu(it)=\tfrac{2i}\pi e^{-\nu\pi i/2}K_\nu(t)+2e^{\nu\pi i/2}I_\nu(t),\\
H^{(1)}_\nu(-it)&=-\tfrac{2i}\pi e^{\nu\pi i/2}K_\nu(t)+2e^{-\nu\pi i/2}I_\nu(t),\qquad
Y_\nu(it)=e^{(\nu+1)\pi i/2}I_\nu(t)-\tfrac2\pi e^{-\nu\pi i/2}K_\nu(t),
\end{align*}
the last from $Y_\nu=(H^{(1)}_\nu-H^{(2)}_\nu)/2i$ \cite[10.4.4]{DLMF} (cf.\ \cite[10.27.11]{DLMF}).

(i) On $\RR_{>0}$, $H^{(1)}_\nu=J_\nu+iY_\nu$ with $J_\nu,Y_\nu$ real, and $J_\nu,Y_\nu$ have no common zero since
$\mathcal W\{J_\nu,Y_\nu\}=2/(\pi t)$ \cite[10.5.2]{DLMF}. On $i\RR_{>0}$, $K_\nu(t)>0$. On $-i\RR_{>0}$, a zero gives
$I_\nu(t)\ne0$ (else $K_\nu(t)=0$) and $e^{\nu\pi i}=-i\pi I_\nu(t)/K_\nu(t)\in i\RR$, so $2\nu$ is an odd integer.

(ii) A zero at $it$ gives $I_\nu(t)\ne0$ and $e^{(2\nu+1)\pi i/2}=\frac2\pi K_\nu(t)/I_\nu(t)\in\RR$, so $2\nu+1\in2\ZZ$.
Zeros at $-it$ are conjugates of zeros at $it$.

(iii) Here $\cos\nu\pi\ne0$ and $\sin\nu\pi\ne0$. By \cite[10.11.5]{DLMF},
$H^{(1)}_\nu(te^{\pi i})=-e^{-\nu\pi i}H^{(2)}_\nu(t)=-e^{-\nu\pi i}(J_\nu(t)-iY_\nu(t))\ne0$, as in (i). By
\cite[10.11.2]{DLMF} with $m=1$, $Y_\nu(te^{\pi i})=e^{-\nu\pi i}Y_\nu(t)+2i\cos(\nu\pi)J_\nu(t)$. If this vanishes, then
$Y_\nu(t)\ne0$ (otherwise $J_\nu(t)\ne0$ and the second term alone would vanish), and
$e^{-\nu\pi i}=-2i\cos(\nu\pi)J_\nu(t)/Y_\nu(t)\in i\RR$, so $\cos\nu\pi=0$, which is excluded. By
\cite[10.34.2]{DLMF} with $m=1$, $K_\nu(te^{\pi i})=e^{-\nu\pi i}K_\nu(t)-\pi iI_\nu(t)$; since $K_\nu(t)>0$, a zero gives
$e^{-\nu\pi i}=\pi iI_\nu(t)/K_\nu(t)\in i\RR$, again $\cos\nu\pi=0$. Finally, by \cite[10.4.8]{DLMF} and
$J_{\pm\nu}(te^{\pi i})=e^{\pm\nu\pi i}J_{\pm\nu}(t)$ \cite[10.11.1]{DLMF},
\[
H^{(2)}_\nu(te^{\pi i})=\frac{i}{\sin\nu\pi}\bigl(e^{-\nu\pi i}J_{-\nu}(t)-e^{2\nu\pi i}J_\nu(t)\bigr),
\]
which vanishes if and only if $J_{-\nu}(t)=e^{3\nu\pi i}J_\nu(t)$. The real numbers $J_{\pm\nu}(t)$ are not both zero,
since $\mathcal W\{J_\nu,J_{-\nu}\}=-2\sin(\nu\pi)/(\pi t)\ne0$ \cite[10.5.1]{DLMF}; so a zero forces $J_\nu(t)\ne0$ and
$e^{3\nu\pi i}\in\RR$, that is $3\nu\in\ZZ$.
\end{proof}

For $\nu=\frac32$ the criterion in (i) is met, and indeed $H^{(1)}_{3/2}(z)=-\sqrt{2z/\pi}\,e^{iz}(z+i)/z^2$
\cite[\S10.49]{DLMF} vanishes at the algebraic point $-i$. For $\nu=\frac13$ the exception in (iii) occurs:
$H^{(2)}_{1/3}(te^{\pi i})=\frac{i}{\sin(\pi/3)}e^{-\pi i/3}(J_{1/3}+J_{-1/3})(t)$ vanishes at $t=\frac23|a_k|^{3/2}$, where
$a_k$ are the zeros of $\Ai$ \cite[9.6.6]{DLMF}.

\begin{corollary}\label{cor:hankel}
Let $\nu\in\QQ$ with $2\nu\notin\ZZ$.
\begin{enumerate}[label=(\alph*)]
\item Every zero of $H^{(1)}_\nu$ with $-\pi<\ph z\le\pi$ is transcendental, and so is every zero of $H^{(2)}_\nu$ with
$-\pi<\ph z<\pi$. On the ray $\ph z=\pi$, $H^{(2)}_\nu$ has no zeros unless $3\nu\in\ZZ$, and at most one algebraic zero.
\item Every zero of $K_\nu$ with $-\pi<\ph z\le\pi$ is transcendental.
\item Every zero of $Y_\nu$ with $-\pi<\ph z\le\pi$ and $z\notin\RR_{>0}$ is transcendental, and at most one positive zero of
$Y_\nu$ is algebraic.
\end{enumerate}
\end{corollary}

\begin{proof}
We first note: \emph{for $a,b\in\Qbar^\times$, the function $aJ_\nu+bJ_{-\nu}$ has at most one algebraic zero in
$\RR_{>0}$.} Indeed, if $x_1\ne x_2$ were positive algebraic zeros, then with $\sigma_i=(x_i/2)^{2\nu}\in\Qbar^\times$ the
vector $(\Gamma(1-\nu),\Gamma(1+\nu))\ne0$ would lie in the kernel of the matrix with rows
$(a\sigma_ij_\nu(x_i),\,bj_{-\nu}(x_i))$, $i=1,2$ (as in the proof of Theorem~\ref{thm:H}(ii)), so
$\sigma_1j_\nu(x_1)j_{-\nu}(x_2)-\sigma_2j_\nu(x_2)j_{-\nu}(x_1)=0$. This contradicts Proposition~\ref{prop:h2} with
$(s,t)=(x_1,x_2)$ (note $x_1^2\ne x_2^2$), since $X_1,Y_1$ are algebraically independent on each factor.

(a) By \cite[10.4.7]{DLMF}, $H^{(1)}_\nu=(J_{-\nu}-e^{-\nu\pi i}J_\nu)/(i\sin\nu\pi)$, a combination as in
Theorem~\ref{thm:H}(ii) with $a=-e^{-\nu\pi i}/(i\sin\nu\pi)$, $b=1/(i\sin\nu\pi)$, both algebraic and nonzero. In the
sector $-\pi<\ph z<\pi$, the points with $z^2\in\RR$ are those of $\RR_{>0}\cup i\RR_{>0}\cup(-i\RR_{>0})$, where
$H^{(1)}_\nu$ has no zeros (Lemma~\ref{lem:axes}(i)); on the ray $\ph z=\pi$ it has none by Lemma~\ref{lem:axes}(iii).
For $H^{(2)}_\nu$ in the open sector use $H^{(2)}_\nu(\bar z)=\cj{H^{(1)}_\nu(z)}$. On the ray $\ph z=\pi$, by
Lemma~\ref{lem:axes}(iii), the zeros of $H^{(2)}_\nu$ are the points $te^{\pi i}$ (that is, $-t$) with $t>0$ a zero of
$e^{3\nu\pi i}J_\nu-J_{-\nu}$, and there are none unless $3\nu\in\ZZ$; $-t$ is algebraic if and only if $t$ is, so the note
above applies.

(b) If $K_\nu(s)=0$ and $-\pi<\ph s<\frac\pi2$, then $H^{(1)}_\nu(is)=0$ with $-\frac\pi2<\ph(is)<\pi$; if
$\frac\pi2\le\ph s<\pi$, then $H^{(2)}_\nu(-is)=0$ with $0\le\ph(-is)<\frac\pi2$ (rotation formulas above). Apply (a). On
the ray $\ph s=\pi$, $K_\nu$ has no zeros (Lemma~\ref{lem:axes}(iii)).

(c) $Y_\nu=(\cos\nu\pi\,J_\nu-J_{-\nu})/\sin\nu\pi$ \cite[10.2.3]{DLMF}, with $\cos\nu\pi\ne0$ since $\nu\notin\frac12+\ZZ$.
Theorem~\ref{thm:H}(ii) and Lemma~\ref{lem:axes}(ii), (iii) give the first claim, and the note above with
$a=\cos\nu\pi$, $b=-1$ gives the second.
\end{proof}

The last claim of (c) is the one sketched in \cite[\S7, Variants]{CE}. Together with the first claim it shows that the
zeros of $Y_\nu$ on the whole principal branch $-\pi<\ph z\le\pi$ contain at most one algebraic number; this settles
the case of complex zeros (in particular $x_2=-x_1$) left open there.

\begin{remark}[Other sheets]\label{rem:sheets}
On the Riemann surface of $\log z$, $J_{\pm\nu}(ze^{2\pi il})=e^{\pm2\pi il\nu}J_{\pm\nu}(z)$ by \eqref{eq:Jj} (or
\cite[10.11.1]{DLMF}), so the
continuation of $aJ_\nu+bJ_{-\nu}$ to the $l$-th sheet, at a point over $s$, is $ae^{2\pi il\nu}J_\nu(s)+be^{-2\pi il\nu}J_{-\nu}(s)$,
again of the form in Theorem~\ref{thm:H}(ii). Hence every zero of $H^{(1)}_\nu$ on any sheet whose projection $s$
satisfies $s^2\notin\RR$ is transcendental. Points over the axes are not covered. For instance on the lip
$\ph z=-\pi$, $H^{(1)}_{1/3}(te^{-\pi i})=e^{\pi i/3}(J_{1/3}+J_{-1/3})(t)/(i\sin\frac\pi3)$, which vanishes at
$t=\frac23|a_k|^{3/2}$, $a_k$ the zeros of $\Ai$ \cite[9.6.6]{DLMF} (this is the conjugate of the exception for
$H^{(2)}_{1/3}$ on $\ph z=\pi$ noted after Lemma~\ref{lem:axes}). There only an ``at most one'' statement is available:
(I7) applied to the zeros $a_k$, since $t$ is algebraic if and only if $|a_k|$ is.
\end{remark}

\begin{remark}[Control: half-integer order]\label{rem:half}
For $\nu=\frac52$, $H^{(1)}_{5/2}(z)=\sqrt{2z/\pi}\;ie^{iz}(z^2+3iz-3)/z^3$ \cite[\S10.49]{DLMF} has the algebraic zeros
$(\pm\sqrt3-3i)/2$, off the axes. The argument fails at (I3): for $\nu\in\frac12+\ZZ$ the functions $j_{\pm\nu}$ are
$e^{\pm iz}$ times rational functions, the Galois group is not $\SL$, and Proposition~\ref{prop:h2} is false (the four
values at $s,\bar s$ have transcendence degree at most $2$). Numerically the bilinear relation of
Theorem~\ref{thm:H}(i) holds at these zeros to $3\cdot10^{-81}$. This is expected: by Lemma~\ref{lem:re}(a) the relation
holds at every zero, and since Proposition~\ref{prop:h2} fails here, nothing excludes it.
\end{remark}

\subsection{The Aharonov--Bohm hard disk}
In units $\hbar=2m=e=1$, a particle outside the disk $|x|\le R$ threaded by a flux $\Phi$ through the origin has
Hamiltonian $(-i\nabla-\mathbf A)^2$ with $\mathbf A=\alpha(-x_2,x_1)/|x|^2$, $\alpha=\Phi/2\pi$ the flux in units of the
flux quantum \cite{AB59}, and Dirichlet condition at $|x|=R$. In polar coordinates
$(-i\nabla-\mathbf A)^2=-\partial_r^2-r^{-1}\partial_r+r^{-2}(-i\partial_\theta-\alpha)^2$, so the partial waves
$e^{im\theta}u(r)$, $m\in\ZZ$, satisfy Bessel's equation of order $\nu_m=|m-\alpha|$ in $kr$, where $k^2$ is the energy.
The outgoing solution is $H^{(1)}_{\nu_m}(kr)\sim\sqrt{2/(\pi kr)}\,e^{i(kr-\nu_m\pi/2-\pi/4)}$ \cite[10.17.5]{DLMF}. Let
$u_{\mathrm{reg}}(r)=J_{\nu_m}(kr)H^{(1)}_{\nu_m}(kR)-H^{(1)}_{\nu_m}(kr)J_{\nu_m}(kR)$, which vanishes at $r=R$. By
\cite[10.5.3]{DLMF}, $\mathcal W=\mathcal W_r\{u_{\mathrm{reg}},H^{(1)}_{\nu_m}(k\cdot)\}=\frac{2i}{\pi r}H^{(1)}_{\nu_m}(kR)$.
The radial operator $-r^{-1}(ru')'+\nu_m^2r^{-2}u$ is symmetric for the weight $r\,dr$, so the partial-wave resolvent
kernel is
\[
\frac{u_{\mathrm{reg}}(r_<)H^{(1)}_{\nu_m}(kr_>)}{r\mathcal W}
=\frac{\pi\,u_{\mathrm{reg}}(r_<)H^{(1)}_{\nu_m}(kr_>)}{2i\,H^{(1)}_{\nu_m}(kR)},
\]
with poles at the zeros of $k\mapsto H^{(1)}_{\nu_m}(kR)$; they are genuine, since $J_{\nu_m}$ and $H^{(1)}_{\nu_m}$ have no
common zero. The resonances are these zeros, on the continuation from $\Im k>0$ to the logarithmic cover of
$\CC\setminus\{0\}$; this is the standard definition in even dimensions \cite[Ch.~4]{DZ19}. On the principal sheet, zeros
with $-\frac\pi2<\ph k<0$ correspond to energies $E=k^2$ with $\Im E<0$ (decaying resonances), and zeros with
$-\pi<\ph k<-\frac\pi2$ to energies with $\Im E>0$ on the unphysical sheet (sometimes called anti-resonances); both kinds occur (Table~\ref{tab:num}), and Corollary~\ref{cor:ab} covers both.

\begin{corollary}\label{cor:ab}
Let $\alpha\in\QQ$ with $2\alpha\notin\ZZ$, and $R>0$ algebraic. Every resonance $k$ of the Aharonov--Bohm hard disk,
i.e.\ every zero of $H^{(1)}_{|m-\alpha|}(kR)$, $m\in\ZZ$, with $-\pi<\ph k\le\pi$, is transcendental; the same holds on
the other sheets for $k$ whose projection satisfies $k^2\notin\RR$.
\end{corollary}

\begin{proof}
$\nu_m=|m-\alpha|\in\QQ$ and $2\nu_m=\pm(2m-2\alpha)\notin\ZZ$. Apply Corollary~\ref{cor:hankel}(a) and
Remark~\ref{rem:sheets} to $s=kR$.
\end{proof}

For $2\alpha\in\ZZ$ the method does not apply: for half-integer $\alpha$ all orders are half-integers
(Remark~\ref{rem:half}), and for integer $\alpha$ all orders are integers (Section~\ref{sec:open}).

\section{Airy functions and the Stark $\delta$-atom}\label{sec:airy}

\subsection{Combinations of Airy functions}
By \eqref{eq:aibi}, $\alpha\Ai+\beta\Bi=pc_1f+qc_2g$ with $p=\alpha+\sqrt3\beta$, $q=\sqrt3\beta-\alpha$. Let
$\omega=e^{2\pi i/3}$ and $\kappa=c_2/c_1>0$.

\begin{theorem}\label{thm:AC}
Let $p,q\in\Qbar$, not both zero, and $h=pc_1f+qc_2g$. Then $h$ has at most one algebraic zero. If $q=0$ it has none;
if $p=0$ its only algebraic zero is $0$. If $pq\ne0$, let $\theta=\arg(p/q)$. If $\theta\notin\frac\pi3\ZZ$, $h$ has no
algebraic zero; otherwise every algebraic zero lies on the line
\[
\begin{array}{c|ccc}
\theta\bmod\pi & 0 & \frac\pi3 & -\frac\pi3\\\hline
\textup{line} & \RR & \omega^2\RR & \omega\RR
\end{array}
\]
\end{theorem}

\begin{proof}
If $q=0$ or $p=0$, then $h$ is a nonzero multiple of $f$ or of $g$. Since $f(0)=1$, $g(0)=0$, and $f(u)g(u)\ne0$ for
$u\in\Qbar^\times$ by (I5)(i) (the entries of a generic point of $\SL$ are nonzero), the claims follow. Let now $pq\ne0$.
Since $h(0)=pc_1\ne0$, let $s\in\Qbar^\times$ be a zero: $pf(s)+\kappa qg(s)=0$. By Lemma~\ref{lem:re}(a) with
$(\kappa_0,\kappa_1)=(1,\kappa)$, $P_0=pX_1$, $P_1=qX_2$ and $f=(f,g)$,
\begin{equation}\label{eq:ac}
p\bar q\,f(s)g(\bar s)-\bar pq\,g(s)f(\bar s)=0.
\end{equation}
If $s^3\notin\RR$, then $s^3\ne\bar s^3$ and $f(s),g(s),f(\bar s),g(\bar s)$ are algebraically independent by (I5)(ii),
so \eqref{eq:ac} is impossible. Otherwise $s=\varepsilon r$ with $r\in\RR\cap\Qbar^\times$ and
$\varepsilon\in\{1,\omega,\omega^2\}$, and $\bar s=\bar\varepsilon r$. By the symmetry in (I5), $f(s)=f(\bar s)=f(r)$,
$g(s)=\varepsilon g(r)$, $g(\bar s)=\bar\varepsilon g(r)$, and \eqref{eq:ac} becomes
$f(r)g(r)(\bar\varepsilon p\bar q-\varepsilon\bar pq)=0$. Here $f(r)g(r)\ne0$ by (I5)(i), so
$p\bar q/(\bar pq)=e^{2i\theta}=\varepsilon^2$, that is $\theta\equiv0$, $-\frac\pi3$, $\frac\pi3\pmod\pi$ for
$\varepsilon=1,\omega,\omega^2$. These classes are disjoint, which proves the location statements. Finally, two
algebraic zeros $s_1\ne s_2$ lie on the same line $\varepsilon\RR$, so $s_1^3=r_1^3\ne r_2^3=s_2^3$. Eliminating $\kappa$
between them gives $f(s_1)g(s_2)-g(s_1)f(s_2)=0$, contradicting (I5)(ii).
\end{proof}

For $\Ai$ ($p/q=-1$) and $\Bi$ ($p=q$) one gets $\theta\equiv0$: algebraic zeros can only be real (for $\Ai$ this is
weaker than (I7)). For $\Ai\pm i\Bi$, $p/q=e^{\mp i\pi/3}$.

\begin{remark}[Corollaries of \cite{CE} by conjugation]\label{rem:star}
If a function $\Psi$ with $\cj{\Psi(z)}=\Psi(\bar z)$ has a non-real zero $s$, then $\bar s\ne s$ is also a zero, and
$s$ is algebraic if and only if $\bar s$ is. Hence (I7) gives: \emph{every non-real zero of $\Bi$ and of $\Bi'$ is
transcendental}, and, since $\erfc$ has no real zeros, \emph{every zero of $\erfc$ is transcendental}; so is every
zero of the Faddeeva function $w(z)=e^{-z^2}\erfc(-iz)$, these being $i$ times the zeros of $\erfc$. Similarly,
Theorem~\ref{thm:AC} recovers the statement for $\Bi$.
\end{remark}

\begin{remark}[Control: creeping waves]\label{rem:creep}
By \cite[9.2.11]{DLMF}, $\Ai(z)+i\Bi(z)=2e^{\pi i/3}\Ai(ze^{-2\pi i/3})$, so the zeros of $\Ai+i\Bi$ are $\omega a_k$, and
$\bar s=\omega s$ for each of them. Here $p=1+i\sqrt3$, $q=-1+i\sqrt3$, $\theta=-\frac\pi3$, $\varepsilon=\omega$, and
$\bar\omega p\bar q-\omega\bar pq=0$: the relation \eqref{eq:ac} is an identity on the line $\omega\RR$. This is the
extreme case of Lemma~\ref{lem:re}(c), with the symmetry $f(\omega z)=f(z)$, $g(\omega z)=\omega g(z)$. The method
correctly stops: ``every zero of $\Ai+i\Bi$ is transcendental'' is equivalent to ``every zero of $\Ai$ is
transcendental'', which is beyond it \cite[\S7]{CE}. Numerically \eqref{eq:ac} vanishes to $10^{-80}$ at the
point $-1.2345\,\omega$, which is not a zero of $\Ai+i\Bi$, but is of size $1$ at a generic point.
\end{remark}

\subsection{The Stark $\delta$-atom}
Let $\lambda\ne0$ be real and $F>0$, and consider $H=-d^2/dx^2-\lambda\delta(x)+Fx$ on $L^2(\RR)$. Put
\[
u=-E/F^{2/3},\qquad t=F^{1/3}x+u,\qquad \rho=F^{1/3}/\lambda,\qquad C=\Ai-i\Bi .
\]
For $x\ne0$, $-\psi''+Fx\psi=E\psi$ becomes $\psi_{tt}=t\psi$. As $x\to+\infty$, $\Ai(t)$ is the decaying solution for
every $E$. As $x\to-\infty$ with $\Im E>0$, the decaying solution is $\Ai(\omega t)=\frac12e^{\pi i/3}C(t)$
\cite[9.2.11]{DLMF}; for real $t\to-\infty$, $C(t)\sim\pi^{-1/2}e^{-\pi i/4}|t|^{-1/4}e^{i\frac23|t|^{3/2}}$ \cite[\S9.7]{DLMF}, an
outgoing wave for the time dependence $e^{-iE\tau}$ ($\tau$ the time). Let $\psi_+$ be the solution equal to $\Ai(t)$
for $x>0$, and $\psi_-$ the solution equal to $C(t)$ for $x<0$, each continued to the other half-line by continuity and
the jump condition $\psi'(0^+)-\psi'(0^-)=-\lambda\psi(0)$. The resolvent kernel is $\psi_+(x_>)\psi_-(x_<)/\mathcal W(E)$,
with $\mathcal W$ the Wronskian of $\psi_+,\psi_-$; it is meromorphic in $E\in\CC$, and the resonances are the zeros of
the entire function $\mathcal W$, that is, the poles of the meromorphically continued resolvent kernel. This is the
standard definition of resonances in one dimension \cite[Ch.~2]{DZ19}; for Stark Hamiltonians the rigorous framework
is that of translation and dilation analyticity \cite{AH77,Her79}. On $x>0$ write
$\psi_-=a\Ai(t)+bC(t)$. Since $\mathcal W_t\{\Ai,C\}=-i\mathcal W_t\{\Ai,\Bi\}=-i/\pi$ \cite[9.2.7]{DLMF}, continuity and
the jump condition give, by Cramer's rule, $b=1-\frac{i\pi}\rho\Ai(u)C(u)$, and
$\mathcal W=F^{1/3}b\,\mathcal W_t\{\Ai,C\}$. Hence $E$ is a resonance if and only if
\begin{equation}\label{eq:stark}
\Ai(u)\bigl(\Ai(u)-i\Bi(u)\bigr)=-\frac{i\rho}\pi .
\end{equation}
Equivalently, \eqref{eq:stark} says that there is a nonzero solution equal to a multiple of $\Ai(t)$ for $x>0$ and of
$C(t)$ for $x<0$ satisfying the matching conditions. (If $\Ai(u)=0$, continuity forces the $C$-coefficient to vanish,
since $C(u)=-i\Bi(u)\ne0$, and then the jump condition forces $\Ai'(u)=0$, impossible.)

The resonance condition \eqref{eq:stark} is not new. Multiplied by $i$ it reads $\Ai(u)(\Bi(u)+i\Ai(u))=\rho/\pi$,
which is the condition $\Ai(-\varepsilon)\,\mathrm{Ci}^{(+)}(-\varepsilon)=(2\pi)^{-1}(-\varepsilon_B)^{-1/2}$ of
Cavalcanti, Giacconi and Soldati \cite[Eq.~(22) of the arXiv version]{CGS03}, with $\mathrm{Ci}^{(+)}=\Bi+i\Ai$,
$\varepsilon=EF^{-2/3}=-u$ and $\varepsilon_B=-\frac{\lambda^2}4F^{-2/3}$, so that $(-\varepsilon_B)^{-1/2}=2\rho$ (their
field has the opposite sign, which is undone by $x\mapsto-x$). The model was studied earlier by Geltman \cite{Gel78} and
by Elberfeld and Kleber \cite{EK88}. These works contain no transcendence statements.

As a check, let $\lambda>0$ and $F\to0$ with $E$ near $-\lambda^2/4$. Then $u\to+\infty$, $\Ai(u)^2$ is exponentially
small and $\Ai(u)\Bi(u)\sim1/(2\pi\sqrt u)$ \cite[\S9.7]{DLMF}, so \eqref{eq:stark} becomes $\sqrt u\approx1/(2\rho)$,
i.e.\ $E\approx-\lambda^2/4$, the bound state of $-d^2/dx^2-\lambda\delta$. Numerically, for $\lambda=1$ and
$F=\frac18,\frac1{64},\frac1{512}$ the resonance closest to $-\frac14$ is $E=-0.2869-0.0474i$,
$-0.25129-5.2\cdot10^{-6}i$, $-0.2500191-2\cdot10^{-38}i$.

\begin{theorem}\label{thm:S}
Let $\lambda\ne0$ be real algebraic and $F>0$ algebraic. Every resonance $E$ of $-d^2/dx^2-\lambda\delta(x)+Fx$, i.e.\
every solution of \eqref{eq:stark}, is transcendental.
\end{theorem}

\begin{proof}
$E$ is algebraic if and only if $u$ is, and $\rho$ is real algebraic and nonzero.

\emph{Real $u$.} Then $\Ai(u),\Bi(u)$ are real, and the real part of \eqref{eq:stark} gives $\Ai(u)^2=0$; but then the
left side vanishes while the right side does not. So there are no real $u$ at all, algebraic or not.

\emph{The quadratic in $\kappa$.} By \eqref{eq:aibi}, $C=c_1(1-i\sqrt3)f-c_2(1+i\sqrt3)g$, and $1/\pi=2\sqrt3c_1c_2$.
Dividing \eqref{eq:stark} by $c_1^2$, with $\kappa=c_2/c_1>0$ and $(f,g)=(f(u),g(u))$,
\[
Q(\kappa):=(1+i\sqrt3)g^2\kappa^2+(2\sqrt3i\rho-2fg)\kappa+(1-i\sqrt3)f^2=0 .
\]
Write $Q=a_2\kappa^2+a_1\kappa+a_0$, and let $Q^c=b_2\kappa^2+b_1\kappa+b_0$ be the conjugate polynomial at $\bar u$:
$b_2=(1-i\sqrt3)\bar g^2$, $b_1=-2\sqrt3i\rho-2\bar f\bar g$, $b_0=(1+i\sqrt3)\bar f^2$, with
$(\bar f,\bar g)=(f(\bar u),g(\bar u))$. Since $\kappa$ and $\rho$ are real, Lemma~\ref{lem:re}(a) gives
\[
\mathcal R:=(a_2b_0-a_0b_2)^2-(a_2b_1-a_1b_2)(a_1b_0-a_0b_1)=0,
\]
the resultant of formal degree $(2,2)$, regarded as a polynomial in $(f,g,\bar f,\bar g)$ with coefficients in
$\QQ(i,\sqrt3,\rho)$.

\emph{$u^3\notin\RR$.} The monomial $f^4\bar g^4$ occurs in $\mathcal R$ with coefficient $(1-i\sqrt3)^4=16\omega$, for every
$\rho$: in $(a_2b_0-a_0b_2)^2$ it comes from $(a_0b_2)^2$, and in the second product the degree in $f$ is at most
$1+2=3$. So $\mathcal R$ is a nonzero polynomial, while $f(u),g(u),f(\bar u),g(\bar u)$ are algebraically independent
by (I5)(ii) ($u^3\ne\bar u^3$). Contradiction.

\emph{$u=\varepsilon r$, $r\in\RR\cap\Qbar^\times$, $\varepsilon\in\{\omega,\omega^2\}$.} As in Theorem~\ref{thm:AC},
$(f,g,\bar f,\bar g)=(F_0,\varepsilon G_0,F_0,\bar\varepsilon G_0)$ with $(F_0,G_0)=(f(r),g(r))$ algebraically independent
by (I5)(i). Using $(1\pm i\sqrt3)^2=4\omega^{\pm1}$ and $(1+i\sqrt3)\omega=(1-i\sqrt3)\omega^2=-2$, a direct expansion gives
\[
\mathcal R=-48\rho^2F_0^2G_0^2\quad(\varepsilon=\omega),\qquad
\mathcal R=48\rho F_0^2G_0^2(2\rho+3F_0G_0)\quad(\varepsilon=\omega^2).
\]
(For $\varepsilon=\omega$: $a_2b_0-a_0b_2=0$, $a_2b_1-a_1b_2=-4\sqrt3i\rho G_0^2$, $a_1b_0-a_0b_1=4\sqrt3i\rho F_0^2$. For
$\varepsilon=\omega^2$: $a_2b_0-a_0b_2=-4\sqrt3iF_0^2G_0^2$, $a_2b_1-a_1b_2=4\sqrt3iG_0^2(2\rho+F_0G_0)$,
$a_1b_0-a_0b_1=4\sqrt3iF_0^2(\rho+F_0G_0)$.) In the first case the only coefficient is $-48\rho^2\ne0$; in the second the
coefficient of $F_0^3G_0^3$ is $144\rho\ne0$. Either way $\mathcal R$ is a nonzero polynomial in the independent
$F_0,G_0$, a contradiction. (At $\rho=-\frac32$ the second polynomial is $-216F_0^2G_0^2(F_0G_0-1)$, which vanishes at
$F_0=G_0=1$; a test-point check would therefore miss it, but it is not identically zero.)
\end{proof}

All polynomial identities in this proof were also checked in exact arithmetic over $\QQ(i,\sqrt3)$
(\texttt{code/stark\_resultant.py}); no polynomial gcd over this field is used, only single coefficients.

\section{Numerical examples}\label{sec:num}

Table~\ref{tab:num} lists some of the numbers covered by the theorems, computed with \texttt{mpmath} at $80$ digits
(residuals of the defining equations $\le6\cdot10^{-80}$) and rounded to $30$ significant digits. At each root the
eliminated relation (\eqref{eq:landau-elim}, the bilinear relation of Theorem~\ref{thm:H}(i), or $\mathcal R$) vanishes to
$10^{-79}$ or better, while at generic points it is of size $10^{-2}$ to $1$. None of the real or imaginary parts
satisfies an integer polynomial of degree $\le8$ with coefficients $\le10^6$ (\texttt{findpoly}). These checks are
consistent with the theorems; the proofs do not depend on them.

\begin{table}[h]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Problem & real part & imaginary part\\
\midrule
Landau, $k\lambda_D=\frac12$: $\zeta$ & $2.00204824259924511515001963272$ & $-0.216883038021871042226022778735$\\
\quad $\omega/\omega_p=\sqrt2k\lambda_D\zeta$ & $1.415661888604536429791655$ & $-0.153359466909604834093072$\\
Landau, $k\lambda_D=1$: $\zeta$ & $1.44667320419239338664112183241$ & $-0.601981540371806885163326377293$\\
Landau, $k\lambda_D=2$: $\zeta$ & $1.12752991409827306466722453236$ & $-0.999566240874768425438727091324$\\
2 species (see caption) & $2.02979073737341291641649181932$ & $-0.19668795293070688319724165292$\\
AB, $\alpha=\frac13$, $m=-1$ ($\nu=\frac43$) & $-0.141153904452183476367458522971$ & $-0.88244428611099258628381625078$\\
AB, $\alpha=\frac13$, $m=2$ ($\nu=\frac53$) & $0.14224028090184923591873502682$ & $-1.10355763206901158370653709575$\\
AB, $\alpha=\frac13$, $m=-2$ ($\nu=\frac73$) & $0.719842168467133575518755075868$ & $-1.43207487550594218065729640174$\\
 & $-1.01290860802563213849870318867$ & $-1.31200520334196528917078959058$\\
non-real zero of $\Bi$ & $0.977544886731620685946992706031$ & $2.1412907060387445757491392266$\\
non-real zero of $\Bi'$ & $0.214947074537430567608832870563$ & $1.10060014330279788064719413742$\\
first zero of $\erfc$ & $-1.35481012811200624889985054089$ & $1.99146684283387957728215784262$\\
Stark, $\lambda=1$, $F=\frac18$: $u$ & $1.14763741826113253735424789644$ & $0.189600357498584469263525097617$\\
\quad $E=-F^{2/3}u$ & $-0.28690935456528313433856197411$ & $-0.0474000893746461173158812744042$\\
\bottomrule
\end{tabular}
\caption{Roots covered by Theorems~\ref{thm:L}, \ref{thm:L2}, \ref{thm:S}, Corollary~\ref{cor:ab} and
Remark~\ref{rem:star}, to $30$ significant digits ($\omega/\omega_p$ to $25$). Two species: \eqref{eq:landau2} with
$\alpha=(1,1)$, $\mu=(1,3)$, $k=\frac12$. The AB entries are zeros $s=kR$ of $H^{(1)}_\nu$ (radius $R=1$); for
$\nu=\frac73$ two zeros are listed. The $\Bi,\Bi'$ entries are the non-real zeros of smallest modulus found.}\label{tab:num}
\end{table}

\section{Open problems}\label{sec:open}

\emph{Integer-order Hankel zeros (the hard disk without flux).} For $\nu=n\in\ZZ$,
$H^{(1)}_n=J_n+iY_n$ and $Y_n(z)=\frac2\pi[J_n(z)(\log\frac z2+\gamma)+S_n(z)]$ with $S_n$ built from E-functions
\cite[\S4]{CE}. With $T_n=S_n/J_n$, a zero $s$ satisfies $-\frac{i\pi}2+\gamma+\log\frac s2=-T_n(s)$. Conjugating and
subtracting eliminates $\gamma$ but leaves
\[
\log\Bigl(-\frac s{\bar s}\Bigr)=T_n(\bar s)-T_n(s)\pmod{2\pi i},
\]
a relation between the logarithm of an algebraic number of modulus $1$ and E-function values. Excluding it is a
Schanuel-type problem, outside the Siegel--Shidlovskii theory. So we cannot show that the resonances of a plain hard
disk (or a hard sphere in even dimension) are transcendental.

\emph{Drifting Maxwellians.} With drifts, $Z(\mu_s(\zeta-u_s))$ replaces $Z(\mu_s\zeta)$ in \eqref{eq:landau2}. The
elimination step goes through unchanged, but the axis exclusions and the distinctness of the points
$-\mu_s^2(\zeta-u_s)^2$ and their conjugates require casework that we have not done. A natural family of controls is
given by the $\kappa$-distributions.

\emph{Neumann conditions.} The Aharonov--Bohm disk with Neumann condition leads to zeros of
$H^{(1)\prime}_\nu$. The elimination step is the same, with the $j$-block coordinates $X_2,Y_2$ also entering; the
non-vanishing on $W_s\times W_{\bar s}$ and the axis lemma have not been worked out.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}